\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\vol}{\operatorname{vol}}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[A curvature test for prescribed segments]{A curvature test for counterexamples to the spatial convex arc problem}
\begin{abstract}
Suppose a length-one spatial hull volume maximizer has
a regular arc point with curvature strictly less than
$2\pi\sqrt{2/3}$, the curvature of the reference helix.
Then there are arbitrarily fine lists of prescribed
positive lengths on which a connected system beats
every nonnegative convex polygonal arc. This applies
both to maximizing paths and to finite trees of arcs
maximizing among continua. A single replacement chord
suffices, with the rest approximated using a number
of edges of order at most the inverse three-halves
power of the chord length for tangents of bounded
variation. No such low-curvature point is assumed
to have been found.
\end{abstract}
\maketitle

\section{A conditional test}
Let $W$ denote sixfold convex hull volume. Put
\[
        B=1/(3\sqrt3\pi),\qquad k_0=2\pi\sqrt{2/3}.
\]
These are $W$ and curvature for the unit-length helix
of pitch angle $\arcsin(1/\sqrt3)$ over one turn.
Take either of the following maximizing objects of
length one, with value $M\ge B$:
\begin{enumerate}
\item an arclength path maximizing $W$ for traversal
length at most one,
\item an embedded finite tree of rectifiable arcs
maximizing $W$ among compact connected sets of
Hausdorff length at most one.
\end{enumerate}
Both kinds exist, with bounded variation tangents
available by \cite{Height,Leaves}.

For a list $l$ of positive lengths of sum one write
$C(l)$ for the maximum of $W$ over injective polygonal
arcs using those lengths in any order, with nonnegative
increasing affine four-point determinants and positive
volume. This is the comparison class of the spatial
problem in \cite{K}. By \cite{Arc}, $C(l)$ is the
maximum absolute signed sum of increasing step triples
for any fixed order.

\begin{theorem}\label{main}
Suppose on the interior of an arc, using local arclength
$x$ starting at a point and increasing in one direction,
the unit tangent satisfies
\[
          \tau(x)=u+xA+o(x)\quad(x\downarrow0),
             \qquad |u|=1,\qquad |A|<k_0
\]
outside a null set. Then for every sufficiently small
$s>0$ a connected system of segments with positive
lengths $l$ of sum one exists with
\[
               \max l_i\sim s,\qquad W>C(l).
\]
In the path case a polygonal path suffices. If the
tangents on all arcs have bounded variation, the list
can have $O(s^{-3/2})$ entries.
\end{theorem}
Thus even an eventual affirmative answer for fine lists
requires the helix curvature as a lower bound at every
such regular point on every maximizer of either kind.
In particular it excludes straight subarcs. This differs
from the conditional sufficiency result in \cite{Graded},
which assumes uniqueness of the connected continuum
helix. Neither hypothesis about the maximizers is
established here.

\section{A discrete penalty}
If $h=\max l_i$ then
\begin{equation}\label{penalty}
          C(l)\le B\left(1-\frac{\pi^2\sum_i l_i^3}
                                        {3(1+\pi^2h^2)}\right).
\end{equation}
Indeed use $r_i^2=l_i/3$ as test weights in the signed
bound of \cite{Arc}. The constraint $\sum l_i^2/r_i^2=3$
holds and the bound is $B\pi y$ where
$\sum\arctan(l_i/y)=\pi$, $y>0$. Thus $\pi y\le1$ and
\[
 1-\pi y=\sum_i\int_0^{l_i}\frac{x^2}{y^2+x^2}\,dx
     \ge\frac{\sum_i l_i^3}{3(y^2+h^2)}
     \ge\frac{\pi^2\sum_i l_i^3}{3(1+\pi^2h^2)} .
\]
This estimate needs no asymptotic expansion of the
optimal weights.

\section{A replacement in one fixed direction}
Write $\gamma$ for the arc in the hypothesis,
$p=\gamma(0)$, and $K_s$ for the hull after replacing
$\gamma([0,s])$ by its chord, leaving the rest fixed.
Let $W_s=6\vol_3 K_s$. We claim
\begin{equation}\label{loss}
       \limsup_{s\downarrow0}\frac{M-W_s}{s^3}
                                  \le\frac{3M|A|^2}{12}.
\end{equation}
Fix an interior point $O$ of the original hull and a
closed ball of radius $r>0$ about it contained in $K_s$
for all small $s$. This follows by Hausdorff convergence
and comparison of support functions. Write
\[
   L_s(x)=p+(x/s)(\gamma(s)-p),\qquad b_s(x)=x(s-x)/2.
\]
Uniformly for $0<x<s$ we have
\[
              L_s(x)-\gamma(x)=b_s(x)(A+o(1)).
\]
Indeed after subtracting the quadratic Taylor polynomial,
the derivative is bounded almost everywhere by $o(s)$.
Subtract the interpolant as well and bound from the
nearer endpoint by $o(s)\min(x,s-x)$.

For fixed $\epsilon>0$ set $v=A+\epsilon(O-p)$ and
move the arc to $\gamma(x)+b_s(x)v$. Every such point
is in $K_s$ for small enough $s$. In fact its difference
from
\[
           (1-\epsilon b_s(x))L_s(x)+\epsilon b_s(x)O
\]
has norm at most $b_s(x)(o(1)+\epsilon O(s))$, where
$O(s)$ here denotes a bound by a constant times $s$.
The ball of radius $\epsilon b_s(x)r$ about that
combination is contained in $K_s$. At the endpoints
the displacement vanishes. This inward correction
allows a single direction of motion even when the
curve is not planar.

Multiply the displacement by a real parameter $t$,
keeping everything else fixed. The resulting sixfold
hull volume is convex in $t$ by projection along $v$:
on each fibre the upper height is a maximum of affine
heights of convex combinations and the lower a minimum.
For $v=0$ it is constant. It is bounded above by $M$
times the cube of total traversal length, using the
sum over arcs for a tree, since the deformed image
remains connected. At zero this bound is exact and
differentiable with derivative
\[
                3M\int_0^s \tau(x)\cdot v\,(s/2-x)\,dx .
\]
Use both signs of $t$ and convexity to obtain this
supporting slope. Evaluation at one, by containment,
gives
\[
 W_s\ge M+3M\int_0^s\tau(x)\cdot v\,(s/2-x)\,dx
       =M-\frac{3M}{12}\,A\cdot v\,s^3+o_\epsilon(s^3).
\]
Letting $\epsilon$ decrease to zero proves \eqref{loss}.

\section{Recovering the length}
Write $d_s=|\gamma(s)-p|$. The variance identity for
the unit tangent gives
\[
 s^2-d_s^2=\frac12\int_0^s\int_0^s|\tau(x)-\tau(y)|^2
                                \,dx\,dy
              =|A|^2s^4/12+o(s^4).
\]
Consequently the new total length is
$L_s^*=1-s+d_s=1-|A|^2s^3/24+o(s^3)$. After scaling
back, \eqref{loss} implies
\[
  \limsup_{s\downarrow0}\frac{M-W_s/(L_s^*)^3}{s^3}
                     \le\frac{3M|A|^2}{24}.
\]
For $M=B$ this upper bound is strictly smaller than
$B\pi^2/3$ since $|A|^2<8\pi^2/3$. For $M>B$ there
is already a constant advantage.

Approximate all remaining arcs by inscribed polygons
keeping the replacement chord intact, using mesh less
than $s/2$ and sixfold volume loss at most $\delta s^3$
for a sufficiently small fixed $\delta>0$. This is
possible by Hausdorff continuity. Delete zero steps.
Total length is at most $L_s^*$, and can be taken
tending to one by rectifiability. Scale to unit total
length. The distinguished step now has length asymptotic
to $s$, so \eqref{penalty} deducts at least
$(B\pi^2/3+o(1))s^3$ from $B$. The strict comparison
above survives choosing $\delta$ small. This proves
the claimed finite inequality.

For the count, partition the remaining arcs into
$O(N)$ intervals of length at most $1/N$ and tangent
variation on each open interval at most $1/N$.
Use length subdivision together with the quantiles at
multiples of $1/N$ of the cumulative variation measure,
including each distinct cut only once. Atoms at cut
points are harmless. The tangent differs from its
interval mean by at most $1/N$ almost everywhere, so
linear interpolation costs at most $1/N^2$ in uniform
distance and loses at most $O(1/N)$ in total length.
Volume loss is at most $C/N^2$ by dilation using the
fixed interior ball. Taking $N$ the ceiling of a
sufficiently large constant times $s^{-3/2}$ finishes
Theorem~\ref{main}.

\begin{corollary}
If a maximizing embedded three-arm tree with outgoing
unit tangents exists, then the spatial prescribed
segment assertion fails for arbitrarily fine positive
lists.
\end{corollary}
\begin{proof}
The return chord result of \cite{Return} gives an
open straight subarc, where $A=0$.
\end{proof}

The module \texttt{Item20Curvature.lean} checks the
scalar integrand and penalty comparison, interpolation
identities, moments and strict numerical gap. The
geometric argument and limit passages are written proofs.

\end{document}